\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=14pt,headsep=10pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,57,85}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Exact Distance from Tripartite GHZ States to the Null Cone in Local Dimensions Three and Four},
 pdfsubject={Nearest unstable tensors and the slice rank of tensor powers},
 pdfkeywords={three and four levels, GHZ state, null cone, SLOCC, slice rank},
 pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathcal N}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sr}{\operatorname{sr}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand*{\softwaredoi}{10.5281/zenodo.25527022}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Exact Distance from Tripartite GHZ States to the\\[3pt]
Null Cone in Local Dimensions Three and Four\par}
\vspace{8pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalmath.org}{\texttt{mohan@atemporalmath.org}}}\\[3pt]
{\small 22 December 2026}
\end{center}
\begin{abstract}
How close can a tripartite GHZ state come to a tensor that local
determinant-one maps can drive to zero?
The largest squared overlap with a unit vector of this kind is $5/6$
on three levels and $7/8$ on four. In both cases one can attain the
optimum by changing just two levels. For three levels we give an
analytic proof and classify all optimizers. Lean~4 verifies the
three-level distance and overlap. For four levels we reduce the
problem to six support patterns and prove the six inequalities by
integer certificates. We deduce sharp perturbation thresholds for loss
of full slice rank in every fixed grouped tensor power.
\end{abstract}

\sect{The distance problem}
Use the Frobenius norm on $(\C^r)^{\otimes3}$ and the orthonormal basis
$\ket{ijk}=e_i\otimes e_j\otimes e_k$, indexed from zero. Inner products
are linear in the second argument. The null cone $\N_r$ consists of
tensors whose $\mathrm{SL}_r(\C)^3$ orbit has zero in its Euclidean
closure. Equivalently, all homogeneous polynomial invariants of positive degree
under this group vanish on the tensor \cite{bgow}. Put $D_r=\sum_{i=0}^{r-1} e_i^{\otimes3}$ and
$g_r=D_r/\sqrt r$, the Greenberger--Horne--Zeilinger state.

\begin{theorem}\label{main}
For $r=3,4$ one has
\[
 \dist(D_r,\N_r)^2=\tfrac12,\qquad
 \dist(g_r,\N_r)^2=\frac1{2r},\qquad
 \max_{\substack{v\in\N_r\\ \|v\|=1}}|\langle g_r,v\rangle|^2=1-\frac1{2r}.
\]
Put $\ket{\pm}=(e_0\pm e_1)/\sqrt2$. A nearest point to $D_r$ is
\[
 R_r=D_r-\frac{\ket{+++}}{\sqrt2}
 =\frac{\ket{+--}+\ket{-+-}+\ket{--+}}{\sqrt2}
     +\sum_{i=2}^{r-1}\ket{iii}.
\]
For $r=3$ all nearest points arise from $R_3$ by a common permutation
of levels and local diagonal unitaries whose three phases multiply to
one at each level.
\end{theorem}

In the basis $(-,+,2,\ldots,r-1)$ use weights
$(r-1,3-2r,1,\ldots,1)$ on each leg. They sum to zero. The occupied
triples of $R_r$ have weight one or three, so diagonal powers of $s$
with these exponents contract it as $s\downarrow0$. This gives the
upper bound for every $r\ge2$ and recovers the binary construction
\cite{acin,ritz}. For a unit $v\in\N_r$, minimizing
$\|D_r-\lambda v\|^2$ over complex $\lambda$ gives
$r-|\langle D_r,v\rangle|^2$. This proves the equivalence of the
three values. Normalizing nearest points and allowing an overall phase
gives all maximizing unit vectors. If both vectors must have norm one,
the minimum squared distance from $g_r$ is instead
$2-2\sqrt{1-1/(2r)}$, by optimizing the phase.

The question is whether mixing more levels improves the approximation.
Sections~2--6 treat $r=3$, writing $D=D_3$, $g=g_3$ and $R=R_3$.
Sections~7--10 prove the four-level bound independently. We leave
the four-level equality classification open. The integer certificates,
the programs that check them and the Lean proof for three levels are
archived in \cite{software}. Section~\ref{scope} states what each covers.

\paragraph{Relation to a known qutrit state.}
Label the basis $(-,+,2)$ by $0,1,2$ and write $R=W/\sqrt2+\ket{222}$ with
$W=\ket{001}+\ket{010}+\ket{100}$. Filtering one leg by
$\operatorname{diag}(1,1,1/\sqrt2)$ gives $X_3/\sqrt2$, where
$X_3=W+\ket{222}$ is the state of Gharahi and Mancini
\cite[Eqs.~(19), (21), (26)]{gharahi}. The normalized one-party spectra
$(2/5,2/5,1/5)$ and $(1/2,1/4,1/4)$ differ, so no local unitary suffices.

\sect{A single pattern of allowed coordinates}\label{sec:support}
We bypass the classification of nilpotent orbits \cite{di,nurmiev,ve}.

\begin{lemma}\label{support}
Let $\omega=(0,2,3)$ and $\mathcal S=\operatorname{span}\{\ket{ijk}:i+j+\omega_k\ge4\}$.
Every tensor in $\N_3$ belongs, after a possible permutation of the
factors, to a local unitary image of $\mathcal S$. Conversely every such image
consists of null tensors.
\end{lemma}
On slices $k=0,1,2$ a one marks each allowed cell (row $i$, column $j$).
\[
 \begin{pmatrix}0&0&0\\0&0&0\\0&0&1\end{pmatrix}\qquad
 \begin{pmatrix}0&0&1\\0&1&1\\1&1&1\end{pmatrix}\qquad
 \begin{pmatrix}0&1&1\\1&1&1\\1&1&1\end{pmatrix}.
\]
\begin{proof}
Use $(-3,0,3)$ on each of the first two legs and $(-5,1,4)$ on the
third. Each list sums to zero. Their combined weight is $3(i+j+\omega_k)-11$.
Diagonal powers of $s$ with these exponents contract $\mathcal S$ as
$s\downarrow0$. Local invertible maps preserve nullity by conjugation
of the acting group.

Conversely, take $Y\in\N_3$. We use the support form of the
Hilbert--Mumford criterion \cite[Prop.~4.2 of the full version]{bgow}.
Here is a direct derivation. Write each factor of a contracting sequence
in singular value form $U_n\Sigma_n V_n^*$ and pass to a common subsequence on which the
three right singular bases converge. Express $Y$ in these limiting bases.
For each nonzero coordinate, the corresponding coefficient in the
varying bases stays bounded away from zero. Its product of singular
values must tend to zero, since the left factors are unitary.
At one late index all these products are below one. The negative
logarithms of the singular values on each leg sum to zero by the
determinant condition. Reorder each list and its limiting basis together
to get nonincreasing lists $a,b,c$ with $a_i+b_j+c_k>0$ whenever
$Y_{ijk}\ne0$.

Permute the legs so $m=-c_2\ge\max(-a_2,-b_2)$. Since
\[
 (a_0+b_1)+(a_1+b_0)=-a_2-b_2\le2m,
\]
we may assume $a_0+b_1\le m$ by swapping the first two legs. Thus
the slice $k=2$ is $x\otimes e_0$, since $j\ge1$ gives $a_i+b_j+c_2\le0$. We now compress the other two slices to a binary block.

If $x\ne0$, project onto $x^\perp\otimes e_0^\perp$. Let $j=\max\{i:x_i\ne0\}$.
Apply Gram--Schmidt to $x$ followed by the $e_\ell$ with $\ell\ne j$
in increasing order, keeping label $\ell$ for the vector arising from
$e_\ell$. Modulo $x$, each $e_i$ uses only labels $\ell\le i$.
For $i=j$ this follows from
$e_j\equiv-\sum_{\ell<j}(x_\ell/x_j)e_\ell$ modulo $x$.
Since $a_\ell\ge a_i$ for $\ell\le i$, no weight decreases in the block. Delete $a_j,b_0,c_2$ from the lists and
subtract the mean of each remaining pair. Since $x_j\ne0$, the three means sum to
$-(a_j+b_0+c_2)/2<0$, so every occupied weight sum remains positive.

If $x=0$, a unitary change on the other two slices $A,B$ makes
one singular. Indeed $\det(sA+tB)$ has a projective root over $\C$,
even if identically zero, and we can normalize $(s,t)$ to a unit row. Write that slice as $u_1\otimes v_1+u_2\otimes v_2$.
Remove the directions of $u_1$ and $v_2$, choosing any direction for
a zero vector. Projection kills the first summand on the first leg
and the second on the second leg. Give this zero slice weight $-1$,
the other slice weight $1$ and both remaining legs weight zero.

In both cases order the binary weights on leg $h$ as $(-d_h,d_h)$
with $d_h\ge0$. If the triangle inequalities hold, a word of positive weight must have at least two ones. If $d_h$ exceeds the sum of the other
two magnitudes, only the slice with label one on leg $h$ can occur.
Make that slice antidiagonal by singular value decomposition on the
other two legs followed by reversing one basis. Each remaining word then has two ones.

Place the removed directions at $2,2$ and the exceptional slice at
$k=0$. All changes in the binary planes extend by the identity on their
complements, including on leg three. Thus only $220$ can survive at
$k=0$. In the block $i+j+\omega_k\ge4$ means at least two ones in
$(i,j,k-1)$. All other cells with $k>0$ are allowed.
\end{proof}

\sect{Exact distance for a weighted binary diagonal}
The complementary block in Lemma~\ref{support} will be compared with
a two-level diagonal whose coefficients need not have equal modulus.

\begin{lemma}\label{binary}
For $\alpha\in\C$ and $m=|\alpha|$,
\[
 \dist(\alpha\ket{000}+\ket{111},\N_2)=\frac{m}{\sqrt{1+m^2}}.
\]
\end{lemma}
\begin{proof}
For the lower bound assume $m>0$. Write $E=\alpha\ket{000}+\ket{111}$.
For a binary tensor $Y$, contract its first factor against the covector
$x=(x_0,x_1)$ to form the matrix $M_Y(x)$ with entries
$\sum_i x_iY_{ijk}$. Write
\[
 \det M_Y(x)=x^{\mathsf T}Q_Y x
\]
with $Q_Y$ symmetric. The discriminant $-4\det Q_Y$ is Cayley's
$2\times2\times2$ hyperdeterminant in the normalization of Bremner,
Bickis and Soltanifar \cite[Def.~1]{bbs}. Determinant-one maps on the last two factors
leave the quadratic unchanged. A determinant-one map on the first
factor gives a determinant-one substitution in its variables.
Consequently $\det Q_Y$ is invariant. By continuity it vanishes for
$Y\in\N_2$. Over $\C$ a binary quadratic of rank at most one is the
square of a linear form, allowing the zero form.

Suppose such a $Y$ satisfies $\|E-Y\|<m/\sqrt{1+m^2}$. Along the path
\[
 x(\theta)=(e^{i\theta}/m,e^{-i\theta}),\qquad 0\le\theta\le\pi,
\]
the matrix $U(x)=M_E(x)$ is unitary with constant determinant $\alpha/m$.
Contraction and the norm assumption give
\[
 \|U(x)^*M_Y(x)-I\|_{\mathrm{op}}\le \|x\|\,\|Y-E\|<1.
\]
Both eigenvalues of $U(x)^*M_Y(x)$ lie in the open right half-plane. Their arguments
therefore sum to a number strictly between $-\pi$ and $\pi$, so the
determinant avoids the nonpositive real axis. Yet this determinant
equals $(m/\alpha)\det M_Y(x)=f(x)^2$ for a fixed linear form $f$, since the factor $m/\alpha$ has a constant square root.
The endpoints of the path are negatives of each other. Hence
$\operatorname{Re} f(x)$ must vanish somewhere, forcing $f(x)^2$ to
be nonpositive real. This proves the lower bound.

For attainment, make $\alpha$ nonnegative by a local unitary if needed.
Use the orthonormal basis
\[
 w=\frac{e_0+m e_1}{\sqrt{1+m^2}},\qquad
 v=\frac{-m e_0+e_1}{\sqrt{1+m^2}}
\]
on each factor. In $m\ket{000}+\ket{111}$ the coefficient on
$w^{\otimes3}$ is $(m+m^3)/(1+m^2)^{3/2}=m/\sqrt{1+m^2}$.
Each coefficient with exactly one $v$ vanishes because its numerator
is $-m^2+m^2$. Delete the $w^{\otimes3}$ term. All remaining terms
have positive total weight under $(-1,1)$ on $(w,v)$, so the
remainder is null. This includes $m=0$.
\end{proof}

\paragraph{Relation to the qubit overlap.}
At $m=1$ the distance formula gives squared overlap $3/4$ between
the normalized two-level diagonal and the best unit null tensor.
The attaining state is a three-qubit $W$ state in a local basis.
This recovers the GHZ--$W$ value of Ac\'in et al.\
\cite[Eq.~(6)]{acin} and Ritz, Spee and G\"uhne
\cite[\S3.1 and Appendix]{ritz}. In three levels we must also control
coupling between this binary block and the third level.

\newpage
\sect{Loss on a slice and its complementary block}
Permuting the legs fixes $D$. By Lemma~\ref{support} and orthogonal
projection, $\dist(D,\N_3)^2$ is the minimum over unitary $U_s$ of
\begin{equation}\label{target}
 \mathcal L(T)=\sum_{i+j+\omega_k<4}|T_{ijk}|^2,\qquad
 T=(U_1\otimes U_2\otimes U_3)D .
\end{equation}
In fact the nearest point in any fixed unitary image of $\mathcal S$ is the
projection onto it, and the inverse unitaries also run through all
unitaries.

Every fixed-index slice of $T$ has squared norm one. For instance, fixing
$k$ gives a linear combination of the orthonormal matrices formed from
corresponding columns of $U_1,U_2$, with coefficients in row $k$ of
$U_3$. In the slice $k=0$ only the entry $220$ is allowed. Put
$p=|T_{220}|^2$. If $p\le1/2$, this slice alone gives $\mathcal L(T)\ge1/2$.

Suppose $p>1/2$. Take rows $2,2,0$ of $U_1,U_2,U_3$, respectively.
Their squared moduli give three probability vectors. Any two have dot
product at least $p$, by Cauchy--Schwarz against the third row in
$T_{220}$. For the first two vectors $q,q'$ this gives
$1/2<p\le\sum_i q_iq'_i\le(\max_i q_i)\sum_i q'_i=\max_i q_i=:M$.
If another vector gives mass $v$ to that column, their dot product is at
most $Mv+(1-M)(1-v)$. This upper bound exceeds $1/2$
by $(M-1/2)(2v-1)$, so $v>1/2$ for both remaining vectors.

Move the common dominant column to the last position in all three matrices.
This simultaneous permutation fixes the diagonal sum. For block notation
move the distinguished row of each matrix to the last position too,
preserving the order of the other rows. The reordered matrices have form
\[
 \begin{pmatrix}H_s&a_s\\ b_s^{\mathsf T}&z_s\end{pmatrix},
 \qquad |z_s|^2>1/2,\qquad s=1,2,3.
\]
Here $H_s$ is two by two and $b_s^{\mathsf T}$ is an ordinary transpose.
Unitarity gives
\[
 H_s^*H_s=I-\overline b_s b_s^{\mathsf T},\qquad
 H_s\overline b_s=-a_s\overline z_s,\qquad
 \|b_s\|^2=1-|z_s|^2.
\]
The least singular value of $H_s$ is $|z_s|$, so
$H_s^{-1}a_s=-\overline{b_s/z_s}$. Define
\[
 S=\prod_s|z_s|^2,\qquad r_s=\|b_s/z_s\|,\qquad
 t=\prod_s r_s<1,\qquad tX=\bigotimes_s\overline{b_s/z_s}.
\]
Take $X$ to be a unit product tensor, arbitrary if $t=0$.
With $d=|X_{000}|+|X_{111}|$, expansion of the distinguished entry gives
\begin{equation}\label{p}
 p=S\left|1+t\,\overline{X_{000}+X_{111}}\right|^2\le S(1+td)^2.
\end{equation}

The complementary block uses the original row sets $\{0,1\},\{0,1\}$
and $\{1,2\}$. Numbering each pair from zero, the block is
\[
 C=(H_1\otimes H_2\otimes H_3)(D_2-tX).
\]
After pulling back by $\bigotimes_s H_s^{-1}$, the first two columns
give $D_2$ and the last gives $-tX$ from the three minus signs. The forbidden entries of
$C$ are $000,001,010,100$, by \eqref{target}. In the original labels these
are $001,002,011,101$, exactly the forbidden cells outside $k=0$.
Set them to zero to
obtain $C'$. Each remaining entry has positive total weight for weights
$(-1,1)$ on each factor, so $C'\in\N_2$.

These two disjoint sets of cells give the exact decomposition
\begin{equation}\label{split}
 \mathcal L(T)=1-p+\|C-C'\|^2.
\end{equation}

\newpage
\sect{The sharp lower bound}
Continue with $p>1/2$. Put $\delta=\dist(D_2-tX,\N_2)$. The inverse image of $C'$ under
$\bigotimes_s H_s$ is also null. Multiplying the three least singular
values gives
\[
 \|C-C'\| \ge \sqrt S\,
 \left\|D_2-tX-\left(\bigotimes_s H_s^{-1}\right)C'\right\|
 \ge \sqrt S\,\delta .
\]
Combining \eqref{p} and \eqref{split} gives
\[
 \mathcal L(T)\ge 1-p+S\delta^2
     \ge 1+S\bigl(\delta^2-(1+td)^2\bigr).
\]
Expanding $\prod_s(1+r_s^2)$ and applying the arithmetic--geometric
mean inequality to each of the two middle sums gives
\[
 \frac1{2S}=\frac12\prod_s(1+r_s^2)
 \ge \tfrac12(1+t^{2/3})^3=:B.
\]
It remains to show that
\begin{equation}\label{scalar}
 \delta^2+B\ge(1+td)^2.
\end{equation}

The idea is to keep track of the deficit $1-d$. When it is small,
$X$ is close to one diagonal basis vector up to phase, so the weighted
binary estimate applies. A larger deficit reduces the right side of
\eqref{scalar} directly.

When $t=0$, Lemma~\ref{binary} gives $\delta^2=1/2$ and $B=1/2$.
For $0<t<1$ swap the two labels simultaneously in the binary distance
problem if necessary. This preserves $D_2,\N_2,d$ and allows us to write
$c=|X_{000}|\ge s=|X_{111}|$. No swap of the original support is needed.

Let $x=c^{1/3}$ and $y=s^{1/3}$. H\"older's inequality on the three
unit factors of $X$ gives $x^2+y^2\le1$. Since $y^3\le x(1-x^2)$, we choose the coefficient $3/2$ so that
$x^3+\tfrac32x(1-x^2)$ has derivative zero at $x=1$. Thus
\[
 c+\tfrac32s\le x^3+\tfrac32x(1-x^2)
 =1-\tfrac12(1-x)^2(2+x)\le1.
\]
Thus $\varepsilon=1-d\ge s/2$ and $1-c=\varepsilon+s\le3\varepsilon$. For a suitable unit phase $\zeta$,
$\|X-\zeta\ket{000}\|^2=2(1-c)\le6\varepsilon$. Apply Lemma~\ref{binary}
with $\alpha=1-t\zeta$ and use $|\alpha|\ge1-t$. The triangle inequality
and monotonicity of $m/\sqrt{1+m^2}$ give
\[
 a:=\frac{1-t}{\sqrt{2-2t+t^2}}\le\delta+t\sqrt{6\varepsilon}.
\]
The gain $(1+t)^2-(1+td)^2=t\varepsilon(2+t+td)$ is at least
$b\varepsilon$ with $b=t(2+t)$, independently of $d$. Apply Cauchy--Schwarz to
$(\delta,\sqrt{b\varepsilon})$ and $(1,t\sqrt{6/b})$ to get
\[
 \delta^2+(1+t)^2-(1+td)^2\ge\delta^2+b\varepsilon
 \ge\frac{a^2b}{b+6t^2}.
\]
It suffices to bound $(1+t)^2-B$ by this last lower bound. Set $u=t^{1/3}$. Then
\[
 \frac{(1+t)^2-B}{(1-t)^2}
 =\frac12-\frac{3u^2}{2(1+u+u^2)^2}
 \le\frac{1+5t}{2(1+8t)}
 <\frac{2+t}{(2+7t)(2-2t+t^2)}.
\]
The first inequality follows from
$1+8u^3-u(1+u+u^2)^2=(1-u)((1-u^2)^2+3u^3)$.
For the second, the cross-product difference is
$t(1-t)(35t^2-18t+4)>0$ since the quadratic has discriminant $-236$.
The last fraction times $(1-t)^2$ equals
$a^2b/(b+6t^2)$. Thus \eqref{scalar} holds, strictly for $0<t<1$. Consequently
\[
 \mathcal L(T)\ge 1-SB\ge \tfrac12 .
\]
This proves the distance and overlap in Theorem~\ref{main} for $r=3$.

\newpage
\sect{All nearest points in three levels}
Let $Y$ be nearest to $D$. By Lemma~\ref{support}, after a possible
leg permutation $Y$ lies in a local unitary image of $\mathcal S$. It must be
the orthogonal projection onto that subspace, since the entire subspace
is null. Hence in the coordinates of \eqref{target} the residual
$D-Y$ consists exactly of the discarded entries of $T$. The slice $k=0$ alone costs
$1-p$, so attaining loss $1/2$ requires $p\ge1/2$. In both remaining
cases the residual is a product tensor.

\paragraph{Case $p>1/2$.}
Strictness in Section~5 rules out $0<t<1$. For $t=0$ some $b_s$ vanishes,
so $p=S$ by \eqref{p} and $C=(\bigotimes_s H_s)D_2$. With $\delta^2=1/2$ the loss
is at least $1-S/2$. Thus $S=1$.
All three distinguished rows isolate the same diagonal summand at
$220$. The remaining tensor is the binary block $C$, a local
unitary image of $D_2$.

Write $|J|$ for the number of ones in a binary word $J$ of length
three. The block has squared norm two and
\[
 \sum_J |J|\,|C_J|^2=3,
\]
because each of the three slices obtained by fixing one label to one
has squared norm one. The retained mass $3/2$ lies on words of weight
at least two, so it accounts for the whole sum. Only $000$ can have
been discarded with nonzero coefficient.

\paragraph{Case $p=1/2$.}
The forbidden entries outside the slice $k=0$ all vanish. Their
squared moduli have zero first variation. Since the full loss is
minimal over all triples of unitaries, $p$ is stationary under
unrestricted variations of their distinguished rows. Each row may
vary independently on its unit sphere by local unitary rotations.

Write the transposes of these rows as $u,v,w$ and put $\eta=\sum_i u_i v_i w_i$.
For fixed $v,w$ the function $p$ is the squared modulus of the inner
product of $u$ with $q=(\overline{v_iw_i})_i$. At a stationary
point of nonzero value the unit vector $u$ is parallel to $q$,
by the rank-one eigenvalue equation $qq^*u=p u$. Hence
\[
 v_iw_i=\eta\overline{u_i},\qquad
 w_i u_i=\eta\overline{v_i},\qquad
 u_i v_i=\eta\overline{w_i}.
\]
If one coordinate is nonzero, the other two at that index must be
nonzero as well. Dividing the modulus equations in pairs shows that
the three moduli agree. Their common value $c>0$ satisfies
$c^2=|\eta|c$, hence $c=|\eta|=1/\sqrt2$. The unit norms force
exactly two occupied indices. Thus the slice
$U_1\operatorname{diag}(w)U_2^{\mathsf T}$ has rank two.
The first two equations and row orthogonality make its distinguished
row and column zero off $220$. Removing that entry therefore leaves
a rank-one matrix, giving a product residual in this case too.

\paragraph{Returning to the original basis.}
Write $D-Y=\lambda u\otimes v\otimes w$ with new unit vectors and
$\lambda=1/\sqrt2$. For any matrix $A$, the first-leg map $I+zA$
is invertible for all sufficiently small $z\in\C$. The transformed $Y$ stays in the cone. Differentiating
the squared distance along both real and imaginary $z$ gives
\[
 0=\langle D-Y,(A\otimes I\otimes I)Y\rangle
   =\lambda u^* A\big((\overline{v_iw_i})_i-\lambda u\big).
\]
Since $A^*u$ is arbitrary, $\overline{v_iw_i}=\lambda u_i$ and
likewise cyclically. Again there are two common occupied levels,
each of modulus $1/\sqrt2$ in every factor. The three phases at
each such level multiply to one. A common permutation and diagonal
phases fixing $D$ carry the residual to $\ket{+++}/\sqrt2$.
Conversely these symmetries preserve nullity and distance. Since
$R$ is symmetric in the legs, this proves the three-level case of Theorem~\ref{main}.\hfill$\square$

\newpage
\sect{Four levels and six supports}\label{four}
In dimension four a slice can retain its entire mass in two entries
of squared modulus $1/2$. For instance take $(e_2+e_3)/\sqrt2$ as
row zero on the first leg, the identity on the second and the exchange
of 2 and 3 on the third. The slice has support $23,32$.
A support permitting $23,32,33$ therefore need not yield the dominant
column used in Section~4. We instead bound several slices together.

Put $I=\{0,1,2,3\}$, $T=(U\otimes V\otimes J)D_4$ for three independent
unitaries and $p_x=|T_x|^2$ for $x\in I^3$. For $H\subset I^3$ let
\[
 L_H(T)=\sum_{x\notin H}p_x,\qquad \ell(H)=\min_{U,V,J}L_H(T).
\]
The minimum exists by compactness. A \emph{matching} is a set of four
triples using each label exactly once on each leg.

\begin{lemma}\label{cover}
The squared distance from $D_4$ to $\N_4$ is the least $\ell(H)$
among the six rows below. A digit string is a list of four costs.
A triple $ijk$ belongs to $H$ when $a_i+b_j+c_k\ge d$.
\end{lemma}

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{r c ccc r cc}
\hline
Row & $d$ & $a$ & $b$ & $c$ & $|H|$ & $\pi_B$ & $\pi_C$\\
\hline
28 & 7 & 0124 & 0135 & 0236 & 34 & 0231 & 2301\\
30 & 7 & 0135 & 0234 & 0234 & 35 & 1230 & 2301\\
31 & 8 & 0124 & 0124 & 0467 & 37 & 0123 & 2310\\
32 & 8 & 0124 & 0234 & 0456 & 37 & 1203 & 1230\\
33 & 8 & 0134 & 0245 & 0345 & 36 & 1230 & 1302\\
34 & 8 & 0146 & 0234 & 0245 & 35 & 1230 & 2301\\
\hline
\end{tabular}
\end{center}

\begin{proof}
The singular value argument of Lemma~\ref{support} works in any
dimension. Sort the three centered weight lists in increasing order.
Their strictly positive sums define an up-set, closed under increasing
any index. A matching would have strictly positive weight sum and,
by centering, weight sum zero. Enlarge the support to a maximal
matching-free up-set. For fixed bases, projecting onto this larger
coordinate space can only decrease squared error.

The finite enumeration below gives 188 maximal up-sets, or 43 up to
permutations of the legs. All have a cost description as above with
$\sum_i(a_i+b_i+c_i)=4d-1$. Subtracting each list's mean leaves total
weight at least $1/4$ on every allowed cell. Thus every projection
onto any of these supports is unstable, including when costs tie.
Since permuting legs fixes $D_4$, the required squared distance is the
least of these 43 minima.

Nine rows have $d\le2$. Each slice has mass one, so the total
mass weighted by the original costs is $4d-1$. These costs are
nonnegative. Dropping the forbidden cells therefore gives
$d\sum_{x\in H}p_x\le 4d-1$, hence $L_H(T)\ge 1/d\ge1/2$.
On each displayed row, applying normalized Hadamards on levels 0 and 1
and then the indicated permutations of the second and third legs
(images in label order) attains $1/2$. Only the image of $000$ is lost.

For 28 of the other 34 rows, rotations move the approximant from
support $H$ to a later support $K$. Write $P_H,P_K$ for coordinate
projections. For a minimizer $T$ choose a product unitary $Q$, as in
Section~\ref{enumerate}, with $QP_HT$ supported on $K$. Since $QT$
remains in the orbit of $D_4$,
\[
 \ell(K)\le \|(I-P_K)QT\|^2
 \le \|QT-QP_HT\|^2=\ell(H).
\]
Every chain ends at one of the six displayed rows.
\end{proof}

\newpage
\sect{Checking the reduction}\label{enumerate}
We describe the finite steps in Lemma~\ref{cover} to make their
exhaustiveness verifiable independently of the search that found them.

\paragraph{Enumerating up-sets.}
For each pair $i,j$ record the length $h_{ij}\in\{0,\ldots,4\}$
of the allowed suffix of third labels. Enumerate weakly increasing
rows of length four and stack four rows in coordinatewise increasing
order. Every up-set occurs once. For each permutation $\pi$ of $I$,
sort $h_{i,\pi(i)}$ into $s_1\le\cdots\le s_4$. A matching with
second labels $\pi(i)$ exists exactly if $s_j\ge j$ for all $j$.
The $j$ shortest suffixes need $j$ distinct labels. Conversely,
assign labels $3,2,1,0$ in order of increasing suffix length.
Among the matching-free arrays discard those admitting a matching-free
extension by one cell. This suffices since from a strict up-set
extension one can first add a maximal new cell.
\[
 \begin{array}{lrrrr}
  &\text{up-sets}&\text{matching-free}&\text{maximal}&\text{leg orbits}\\
 \hline
 \text{count}&232\,848&142\,011&188&43
 \end{array}
\]
The supplement compares the maximal arrays as a set with all leg
permutations of the nine low-threshold representatives in
\texttt{cover\_match.py} and the 34 in \texttt{cover.txt}. A second
enumeration uses all $24^2$ matchings as bit masks. No equivalence
between weights and matching avoidance is assumed in other dimensions.

\paragraph{Replaying rotations.}
Row numbers refer to \texttt{cover.txt}. Letters A, B, C denote the
legs and both endpoints are inclusive. Each instruction rotates a
block of tied costs on the approximant. In the indicated fibre,
concentrate the part in that block onto its last coordinate.
This is possible by unitary transitivity on the unit sphere, and a
zero part needs no change. The same unitary acts in every fibre.
Tied costs ensure that it preserves the source coordinate space.
Thus \texttt{B13/330} mixes labels $1,2,3$ on the second leg and
sends the selected part onto $330$. The arrow from 16 to 33 in
\texttt{cover-proof.txt} uses \texttt{C23/113}, \texttt{A23/302},
\texttt{B23/230}. It clears $112,202,220$ in turn. None is refilled
within this arrow, leaving $H_{33}\setminus\{031\}$ as a support bound.
For each arrow the later blocks avoid every cell cleared earlier
in that arrow. The replay allows all other touched fibres to
spread throughout the rotated block.
The script \texttt{audit-cover.py} checks the tie, final containment
and strict increase of row number for every arrow, plus all six
attaining examples. These operations concern the approximating tensor.
We never require the mass of a fixed subset of $T$ to decrease under
a rotation.

\paragraph{Example and audit trail.}
Row 33 illustrates both conventions. Apply the permutations $1230$
and $1302$ to the last two legs of the Hadamard example. Its four
parity cells are $011,023,113,121$, of mass $1/2$ each. The other cells
are $230,302$, each of mass one. Their six costs in this order are
$5,9,8,8,8,8$, so four ties must be kept. The loss is exactly $1/2$.
The following list gives the targets of all 28 rotations or sequences
of rotations. Sources in the second group skip row 28.
\[
\begin{array}{c|rrrrrrrrrrrrrr}
\text{source}&1&2&3&4&5&6&7&8&9&10&11&12&13&14\\
\text{target}&7&9&28&9&21&14&31&28&31&32&34&34&17&32\\ \hline
\text{source}&15&16&17&18&19&20&21&22&23&24&25&26&27&29\\
\text{target}&17&33&24&23&28&26&33&33&31&31&32&32&29&32
\end{array}
\]
In particular a chain can run through several changes of basis,
as in $4\to9\to31$. Only the final containment at each arrow
enters the distance comparison.

\newpage
\sect{Quartic constraints at a minimum}\label{quartic}
Fix a row in Lemma~\ref{cover}, put $F=I^3\setminus H$ and choose a
minimizing triple of unitaries. Write $L=L_H(T)\le1/2$. For cells $a,b$ and a leg $r$, exchange
coordinate $r$ to obtain $a',b'$. Define
\[
 \Gamma_r(a,b)=\operatorname{Re}\big(T_a T_b\overline{T_{a'}T_{b'}}\big),
 \qquad T_{ijk}=\sum_{u\in I} U_{iu}V_{ju}J_{ku}.
\]
In \texttt{FORMAT.md} this rectangle is $Q(a,b,a',b')$.
Let $x$ consist of the $2\,080$ products $p_ap_b$ and the $1\,728$
other distinct real rectangles. An index is an unordered pair of
unordered pairs of cells, the two pairs corresponding to the
unconjugated and conjugated factors. This identifies a monomial with
its conjugate inside the real part. Rectangles with a repeated cell
reduce to mass products. A rectangle varying on two legs is fixed
by the leg pair, two pairs of labels and the remaining label.
When all three legs vary, choose two of the four pairs of opposite
corners in a binary box. This counts
$3\cdot6^2\cdot4+6^3\binom42=1\,728$ rectangles.

\paragraph{Equalities.}
Each flattening of $T$ has orthonormal rows. Put
$m=\sum_{b:b_1=0}p_b=1$, numbering legs from one. The first row of
$Mx=e_0$ is $m^2=1$, and the objective is $f^{\mathsf T}x=mL$.
For each $a,r,h$ put $B=\{b:b_r=h\}$. Impose
$p_a(\sum_{b\in B}p_b-m)=0$. When $h\ne a_r$ put
$B_*=\{b\in B:1_F(b)\ne1_F(b')\}$ and let $s,t$ follow $r$ cyclically.
The remaining three rows for this choice are
\begin{equation}\label{contractions}
 \sum_{b\in B} \Gamma_r(a,b)=0,\qquad
 \sum_{b\in B_*} \Gamma_r(a,b)=0,\qquad
 \sum_{b\in B}\big(\Gamma_s(a,b)-\Gamma_t(a,b)\big)=0 .
\end{equation}

The first follows from orthogonality after multiplication by
$T_a\overline{T_{a'}}$ and taking real parts. For the second, the
forbidden sets in any two rows are nested. Where they differ, only
the lower-index row contributes to $L$. Mix the two rows $u,v$
unitarily with new first row $u\cos\theta+e^{i\phi}v\sin\theta$,
where $u$ denotes the lower-index row. Elsewhere the loss is unchanged.
On the difference $\Delta$ the derivative at zero is
$2\operatorname{Re}(e^{i\phi}\sum_{j\in\Delta}v_j\overline{u_j})$.
It vanishes for $\phi=0,\pi/2$, so the complex overlap is zero.
Multiplying as above, conjugating if necessary, gives the second row.

The last row uses the diagonal structure. For $a=(i,j,k)$ and $r=1$,
one complex sum before taking real parts is
\[
 T_{ijk}\sum_{l,q}T_{hlq}\overline{T_{ilk}T_{hjq}}
 =T_{ijk}\sum_u |U_{hu}|^2\overline{U_{iu}V_{ju}J_{ku}}.
\]
Indeed the $l,q$ sums identify the three latent column labels.
The other sum $T_{ijk}\sum_{l,q}T_{hlq}\overline{T_{ijq}T_{hlk}}$
gives the same expression by the same two column identifications.
Together these give $1+64\cdot3(4+3\cdot3)=2\,497$ rows.

\paragraph{Basic inequalities.}
Write $Gx\le0$. For each rectangle on four distinct cells, keep
the conjugation in $\Gamma$ fixed across all three partitions into pairs
$ab,cd$. For each partition include both signs of
$\pm2\Gamma\le p_ap_b+p_cp_d$, by the modulus bound and the
arithmetic--geometric mean inequality. Add $p_a(L-m/2)\le0$ for
each cell. For each swap of two rows on any leg, let $L_{\rm swap}$
be the resulting loss. Global minimality gives
$p_a(L-L_{\rm swap})\le0$ for every cell $a$. This gives
$10\,368+64+1\,152=11\,584$ inequalities before adding squares.

\newpage
\sect{Six integer certificates}\label{certificates}
\paragraph{Extra squares.}
For an integer vector $v$ add the nonpositive row
$-|\sum_j v_j Z_j|^2$. Each list of quadratic monomials is of one
of the following two types.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item For $Z_j=T_a\overline{T_b}$ the cells differ in at most two
coordinates. Fix the ordered pair of distinct labels on each such coordinate. On all other coordinates the two
cells agree and vary together. This includes the mass list $Z_j=p_a$.
\item For $Z_j=T_aT_b$, fix an unordered pair of distinct labels on each
leg and take the four unordered pairs of opposite corners of that box.
\end{itemize}
In either case the label multisets agree on the two sides of
$Z_j\overline{Z_k}$ in every coordinate. Its real part is a coordinate
of $x$ since any exchange of two coordinates is equivalent, after
reordering the factors, to exchanging the third. The extra inequalities
are obtained by expanding these squares. There is one mass list,
$3\cdot6$ lists with one changing coordinate, $3\cdot6^2\cdot2$
with two, and $6^3$ opposite-corner lists. Reversing all orientations
conjugates a mixed list and leaves its squared modulus unchanged.

\begin{lemma}\label{dual}
For each of the six masks the supplied integers satisfy
\[
 \kappa f=\sigma+G^{\mathsf T}y+M^{\mathsf T}z,\qquad
 \kappa=2z_0>0,\quad \sigma\ge0,\quad y\le0,
\]
where $\sigma$ vanishes outside the mass products.
\end{lemma}
\begin{proof}[Verification by integer arithmetic]
For each row, the first line of its \texttt{.cert} file is $\kappa$.
The files and \texttt{FORMAT.md} write $D$ for $\kappa$ and $d$ for $\sigma$.
Each subsequent line specifies vector, index starting at zero and
signed numerator. Missing terms are zero. The \texttt{.cuts} files
specify the extra row number, list number and vector $v$. Row 28
uses no extra squares. Use the row order in \texttt{FORMAT.md} and
retain the explicit indices of the extra rows. For mask 34 the
382 indices run from 11591 to 13090 with gaps.
Start with $2\kappa f$ and subtract $2\sigma$ and all
rows with their multipliers, doubling each row to clear halves.
Check signs, support, normalization and all $3\,808$ remainders.
\begin{center}
\begin{tabular}{lrrrrrr}
\hline
Row &28&30&31&32&33&34\\ \hline
Nonzero multipliers &3\,724&3\,735&3\,584&4\,043&4\,143&3\,642\\
Extra squares &0&1\,487&1\,055&960&1\,328&382\\
Sum of absolute remainders &0&0&0&0&0&0\\ \hline
\end{tabular}
\end{center}
Extract \texttt{ghz-null-cone-supplement-v1.zip} from \cite{software} and run
\texttt{python3 -I -B verify.py} from its root. The SHA-256 digest
of the supplement's \texttt{SHA256SUMS} file is
\begin{center}\small\ttfamily
f30d47a365a9f9537bf80299f4b487390e2e494fafda97027b5789c20dea9502
\end{center}
Two verifiers use paired cell labels and sorted integer keys,
respectively. For each mask, the test subtracts one from the first
listed inequality multiplier in a copy of the certificate. Both
verifiers reject the altered copy. A third check expands the identities
in 128 real variables. Numerical optimization helped find the integers.
All three checks use exact arithmetic.

For example the additional inequality for $Z_1=T_{000}\overline{T_{100}}$,
$Z_2=T_{011}\overline{T_{111}}$ and coefficients $(1,-1)$ would be
\[
 2\Gamma_1(000,111)-p_{000}p_{100}-p_{011}p_{111}\le0 .
\]
Here the real part pairs $000,111$ on one side with $100,011$ on
the other. This illustrates how each listed square reduces to the
same integer comparison, even in the presence of complex phases.
\end{proof}

Taking the scalar product with the minimizing $x$ gives
$\kappa L=\sigma^{\mathsf T}x+y^{\mathsf T}Gx+z_0\ge\kappa/2$. This proves the
lower bound for every triple of complex unitaries, although
stationarity was imposed only at a minimum. The attaining examples
give equality in every row. Lemma~\ref{cover} now proves the
four-level assertion of Theorem~\ref{main}.\hfill$\square$

\newpage
\sect{When a tensor power loses full slice rank}
A slice is a product of a vector on one leg and a matrix on the other
two. The slice rank $\sr(Y)$ is the least number of slices summing to
$Y$, with the distinguished leg allowed to vary. For three legs this
is also partition rank. We group the $k$ copies of each leg of
$Y^{\otimes k}$ together, giving three legs of dimension $r^k$.

\begin{corollary}\label{power}
For $r=3,4$ and $k\ge1$ let
$E_{r,k}=\{Y\in(\C^r)^{\otimes3}:\sr(Y^{\otimes k})<r^k\}$.
Then
\[
 \dist(D_r,E_{r,k})=\begin{cases}
 1& k=1,\\
 1/\sqrt2& k\ge2.
 \end{cases}
 \qquad
 \sr(R_r)=r,\qquad \sr(R_r^{\otimes2})=r^2-1 .
\]
For $r=3$ and every $k\ge2$ the nearest points are precisely those of
Theorem~\ref{main}.
\end{corollary}

\begin{proof}
For one copy, group at most $r-1$ slices by their distinguished leg.
On each leg project onto the span of the chosen vectors and extend by
identity on the other legs. These projections commute, so the
projection onto the sum of their ranges is bounded above by their
sum. A local projector of rank $s$ captures squared norm $s$ on $D_r$.
The sum of the local ranks is at most $r-1$, leaving squared error at
least one. Dropping a diagonal term attains it. In particular $R_r$
has full slice rank. Equivalently, the largest squared overlap of $g_r$
is $1-1/r$ with unit tensors of slice rank below $r$. It is $1/r$ with unit
product tensors. For $r=3$ the first value is the $2/3$ of
\cite[Observation~2, Table~I and Appendix~E]{denker}.

By B\"urgisser et al.\ \cite[Corollary~6.5 of the full version]{bgow},
a tensor in this equal-dimensional format is null if and only if
some grouped power has deficient slice rank. Thus $E_{r,k}\subseteq\N_r$,
giving the lower bound $1/\sqrt2$ by Theorem~\ref{main}.

In the basis of Section~1, $R_r$ is the direct sum of
$W/\sqrt2$ and $r-2$ singleton tensors, where
$W=\ket{001}+\ket{010}+\ket{100}$. In $W^{\otimes2}$ the two ones
occupy at most two parties. Assign each term to one party with local
pair $00$. This gives at most three slices. Two cannot suffice.
Some party would be distinguished in neither slice. Contraction there
at $00$ gives a $4\times4$ permutation matrix, pairing each binary word
with its bitwise complement. Each proposed slice contributes rank at
most one.

Each product with a singleton preserves the slice rank of the other
factor. The slice rank of $W$ is two by local dimension and rank two on
every flattening. In the grouped square all ordered pairs of summands
use disjoint sets of local pair labels on each leg. Direct-sum additivity
\cite[Theorem~2]{gowers} therefore gives
\[
 \sr(R_r^{\otimes2})=3+2(r-2)\cdot 2+(r-2)^2=r^2-1.
\]
For $k>2$, tensor each of these slices with $R_r^{\otimes(k-2)}$ and
expand the new factors in a basis on its distinguished leg. This costs
at most $r^{k-2}$ slices per original slice. Thus $R_r\in E_{r,k}$ for
all $k\ge2$. Local unitaries preserve these ranks, so the three-level
classification follows by the inclusion and equality of distances.
\end{proof}

For the asymptotics of $W$ see Christandl, Vrana and Zuiddam
\cite[Example~5.2]{cvz}. The proof uses no general submultiplicativity
of slice rank. Corollary~\ref{power} measures a perturbation of the
base tensor before taking powers. Allowing arbitrary perturbations
of $D_r^{\otimes k}$ gives a different distance problem.

\sect{Interpretation and scope}\label{scope}
\paragraph{A sharp fidelity witness.}
Set $P_r=|g_r\rangle\langle g_r|$ and $c_r=1-1/(2r)$.
For $r=3,4$ every convex mixture $\rho$ of projectors onto unit null
tensors satisfies $\operatorname{tr}(\rho P_r)\le c_r$ by linearity.
Equality holds on the projector onto $R_r/\|R_r\|$. A negative
expectation of $c_r I-P_r$ excludes this convex hull. It does not
identify a unique orbit under invertible local maps. For the general
witness framework see Ritz, Spee and G\"uhne \cite[Definition~3]{ritz}.

\paragraph{Origin of the question.}
In OpenAI's two-error approximation model \cite{atg}, Pullagurla
\cite[Theorem~9(1) and \S5]{pullagurla} obtained a lower bound for
slices using at most two directions and asked about three. This led
to the geometric distance problem. We leave the arithmetic question
open. During the investigation it was suggested that the distance
from $D_r$ to the null cone might equal $1/\sqrt2$ for every $r\ge2$.
We could not identify the source of this suggestion. Theorem~\ref{main} proves this value for $r=3,4$.
The cases $r\ge5$ remain open here.

\paragraph{Formal proof and software.}
The archive \cite{software} contains a Lean~4 proof for $r=3$ and the
supplement for $r=4$. Lean defines $\N_3$ by orbit closure as in
Section~1. It proves Lemma~\ref{support} in both directions, the
distances and the overlap in Theorem~\ref{main} and that $R_3$ is a
nearest point, with no extra hypotheses. Its binary estimate and its
compression step differ from Sections~2 and~3. Lean does not cover the
classification of all nearest points, Corollary~\ref{power} or any
statement for $r=4$.

The supplement enumerates the supports, replays the rotations and checks
the identities of Lemma~\ref{dual} in exact integer arithmetic. Its
programs share one specification and one set of data. Only
Sections~\ref{four}--\ref{certificates} show that the integer rows are
valid constraints at a minimum.

\paragraph{Contributions.}
Mohan Kolli steered the investigation and requested attempts to
disprove the conjecture. OpenAI Codex generated the mathematical
arguments, manuscript, code, integer certificates and Lean proofs
and searched the literature. The 20 December draft used \mbox{GPT-6} through
Codex. Anthropic's Claude edited this version. Review by a human
specialist is pending.

\begingroup\small\raggedright

\endgroup
\end{document}